\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\Nm}{\operatorname{N}}

\title[Cyclic spacing and reciprocal powers]{Irreducible sextic pullbacks of cyclic spacing polynomials and reciprocal power sums}
\author{Vedran Men\dj u\v{s}i\'c}
\author{Santiago Pineda Montoya}
\date{1 January 2027}
\thanks{Research manuscript.}
\begin{document}
\begin{abstract}
Let \(P_{m,r}\) count subsets of \(m\) labelled points on a circle
whose successive gaps are at least \(r\). We determine when a
fixed rational substitution of degree six preserves the
irreducibility of every factor of \(P_{m,r}\) at every length.
This holds exactly for \(r=2\) and \(r=3\). For every larger spacing,
a linear factor already gives a counterexample. Nevertheless, for
each \(r\) the full transform is irreducible at small multiples of
large primes, with one explicit exception. The proof combines
strict interlacing and a sharp bound for the largest zero with a
norm criterion for the cubic part of the substitution. We also
characterize when the reciprocal polynomial is Eisenstein by
counting carries. At spacing three, the transform is a reciprocal
power sum, and a derivative argument proves irreducibility at
three times every prime.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
Choose a subset of \(m\) labelled sites on a circle and require
each gap between successive chosen sites to be at least \(r\).
Write \(P_{m,r}(z)\) for the polynomial whose coefficient of \(z^j\)
counts the admissible subsets of size \(j\). We take \(m\ge r\ge2\),
count the empty set once and assign gap \(m\) to a singleton.
For \(m\ge3\), \(P_{m,r}\) is the independence polynomial of the
\((r-1)\)st power of the cycle. Brown and Hoshino
\cite[Theorem~3.3]{BH} give its coefficients. All its zeros are
real by Chudnovsky and Seymour \cite[Theorem~1.1]{CS}, since each
neighbourhood is a union of two cliques.

How much of the factorization of \(P_{m,r}\) survives a rational
change of variable? We consider the substitution associated with
the six permutations of \(0,-1,\infty\). Its relation with
reciprocal power sums is especially simple at spacing three.
Set $A=X^2+X+1$, $B=X(X+1)$ and $J=A^3/B^2$. For $H\in\Q[z]$
of degree $e$ with $H(0)\ne0$, define
\[
 \mathcal T H=A^{3e} H(-1/J),\qquad V_{m,r}=\mathcal T P_{m,r}.
\]
The map \(\mathcal T\) is multiplicative and multiplies degrees by
six. The transformations \(X\mapsto-1-X\) and \(X\mapsto1/X\)
generate the six permutations and preserve \(J\). For the
general relation between quotient maps and orbits of factors see
Schulz \cite[Main Theorem]{Sch}. All irreducibility assertions
below are over \(\Q\) unless another field is specified.

The smallest obstruction occurs on seven sites with spacing four.
Only the empty set and the seven singletons are allowed, so
\(P_{7,4}=1+7z\). Its transform already splits into two cubics as follows.
\[
 A^3-7B^2=(X^3+X^2-2X-1)(X^3+2X^2-X-1).
\]
The question is why this cannot happen at spacings two and three,
even for factors of arbitrarily large degree. The location of the
largest zero supplies the relevant distinction.
\begin{introtheorem}[Spacing and carries]\label{g:first}
For each $r\ge2$ the zeros of $P_{m,r}$ are simple and negative.
For $1\le k<r$ and $m-k\ge r$ the zeros of $P_{m,r}$ and $P_{m-k,r}$
strictly interlace. Their right endpoints satisfy
\[
 \max\{z:P_{m,r}(z)=0\}\ \nearrow\ -\frac{(r-1)^{r-1}}{r^r}
 \quad(m\longrightarrow\infty).
\]
For every $1\le h<r$ and prime $p>\max\{r,r^2-3r+1\}$,
$P_{hp,r}$ is irreducible.
\end{introtheorem}
Theorems~\ref{cyc:eis} and~\ref{cyc:disk} prove Theorem~\ref{g:first},
including an exact reciprocal Eisenstein test valid also for prime powers.

\begin{introtheorem}[Transfer at every spacing]\label{all:transfer}
Fix $r\ge2$. Every irreducible factor $H$ of $P_{m,r}$ has irreducible
$\mathcal T H$ for every $m\ge r$ if and only if
\[
 r\in\{2,3\}.
\]
For every spacing $r\ge2$, if $1\le h<r$ and $p>\max\{r,r^2-3r+1\}$
is prime, then
\[
 V_{hp,r}\text{ is irreducible}\quad\Longleftrightarrow\quad (r,hp)\ne(4,7).
\]
Furthermore, let $q\mid r$ be prime, $e=v_q(r)$ and
\[
 d=tq^a\ge2,\quad 1\le t<q,\quad a\ge0,\quad \gcd(d,e)=1.
\]
Then $P_{rd,r}$ is irreducible. If $r$ is not a perfect cube, $V_{rd,r}$
is irreducible as well.
\end{introtheorem}
Section~\ref{sec:all} proves the assertions. The first obstruction at
each larger spacing already occurs when $P_{m,r}$ has degree one.

Put $I_m=P_{m,3}$ for $m\ge3$. The reciprocal power sum
\[
 U_m(X)=\frac{(-B)^m}{A^{m\bmod3}}
 \left(X^{-m}+1+(-1-X)^{-m}\right)
\]
gives a specific interpretation of the transform at spacing three.
\begin{introtheorem}[Reciprocal power sums]\label{c}
For $m\ge3$, $U_m=(-1)^m V_{m,3}$ is squarefree. Its irreducible factors
correspond bijectively to those of $I_m$, with degrees multiplied by six.
Both polynomials are irreducible for all indices $m\ge3$ in the families
\[
 p,\quad 2p,\quad 3p,\quad 3^a,\quad 2\cdot3^a
 \qquad (p\text{ prime},\ a\ge1).
\]
The complete list of rational zeros of $I_m$ is
\[
 (m,z)=(3,-1/3),(4,-1/4),(5,-1/5),(8,-1/2),(8,-1/6).
\]
\end{introtheorem}
The proof concludes in Section~\ref{sec:mult} with
Theorem~\ref{rec:tripleprime}. The case $3p$ illustrates how the
derivative can detect irreducibility when the first value test fails.

\section{Proof strategy and dependencies}
For a zero \(z_0\) of an irreducible factor, put \(u=-1/z_0\).
Recovering \(X\) from \(u=J(X)\) amounts to solving a cubic
and then a quadratic. The critical value \(27/4\) enters both
equations. If all conjugates of \(u\) lie in \((0,27/4)\), a
unit argument gives the full cubic degree, and a sign condition
gives the quadratic degree. The bound on the largest zero in
Theorem~\ref{g:first} supplies this interval at spacings two
and three.

For larger spacings the interval may fail at some embeddings.
A noncube norm then rules out a root of the cubic in \(\Q(u)\),
and one real embedding in the interval suffices for the quadratic
step. This explains why the prime families in
Theorem~\ref{all:transfer} persist beyond the two spacings with
universal transfer.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=2pt,inner sep=3pt,text width=4.25cm,minimum height=12mm},
ext/.style={box,draw=citeblue,dashed}, main/.style={box,thick,fill=black!6},
arr/.style={-{Stealth[length=1.8mm]}}]
\node[ext] (a) at (0,0) {Cyclic count \\ \cite[Thm.~3.3]{BH}};
\node[box] (b) at (5.10,0) {Carries \ref{cyc:eis} \\ Interlacing \ref{cyc:disk}};
\node[main] (c) at (10.20,0) {Theorem~\ref{g:first} \\ Zeros and prime indices};
\draw[arr] (a)--(b); \draw[arr] (b)--(c);
\node[box] (d) at (0,-1.72) {Cubic and square \\ test \ref{fiber:exact}};
\node[box] (e) at (5.10,-1.72) {Norm test \ref{fiber:norm} \\ Real place \ref{fiber:real}};
\node[main] (f) at (10.20,-1.72) {Theorem~\ref{all:transfer} \\ Transfer and exceptions};
\draw[arr] (d)--(e); \draw[arr] (e)--(f); \draw[arr] (b)--(e); \draw[arr] (c)--(f);
\node[box] (g) at (0,-3.44) {Signed traces \ref{rec:trace} \\ Rational roots \ref{rec:graphs}};
\node[box] (h) at (5.10,-3.44) {Prime families \ref{rec:eisenstein} \\ Derivative \ref{rec:tripleprime}};
\node[main] (i) at (10.20,-3.44) {Theorem~\ref{c} \\ Reciprocal sums};
\draw[arr] (g)--(h); \draw[arr] (h)--(i); \draw[arr] (f)--(i);
\end{tikzpicture}
\caption{The dashed box records a classical formula rederived in the text.
The valuation argument of Proposition~\ref{fiber:divisible} uses
Corollary~\ref{fiber:norm} and the coefficient identity of Lemma~\ref{fiber:real}.
Transfer at spacing three and the rational roots combine in
Theorem~\ref{rec:sextics}, used in the last row.}
\end{figure}
\section{Arbitrary cyclic spacing}\label{cyc:general}
Fix $r\ge2$. On a labelled circle of $m\ge r$ sites let $P_{m,r}(z)$
count subsets with successive cyclic gaps at least $r$, by cardinality.
The empty set contributes one. Set $P_{m,r}=1$ for $1\le m<r$ as an
initial condition. Thus $P_{m,3}=I_m$ for $m\ge3$.
Write $m=rd+s$, $0\le s<r$. With $\alpha_j$ the roots of
$T^r-T^{r-1}-z$, counted with multiplicity, we have
\[
 P_{m,r}(z)=\sum_{i=0}^d
 \frac{m}{m-(r-1)i}\binom{m-(r-1)i}{i}z^i
 =\sum_{j=1}^r\alpha_j^m .
\]
For the counting formula see \cite[Theorem 3.3]{BH}. Indeed, marking
one of $i>0$ selected sites and distributing $m-ri$ excess steps over
the $i$ gaps gives $m\binom{m-ri+i-1}{i-1}$ marked sets.
The power sum follows by extracting $m[t^m]$ from
$-\log(1-t-zt^r)=-\sum_j\log(1-\alpha_jt)$.

\begin{theorem}[Exact reciprocal Eisenstein test]\label{cyc:eis}
Let $m\ge r$, $p$ be prime, $a=v_p(m)$ and $h=m/p^a$.
Write $c_p(u,v)$ for the number of carries in base $p$ addition.
The polynomial $Y^d P_{m,r}(-1/Y)$ is Eisenstein at $p$ exactly when
$h<r$ and
\[
 \begin{cases}
 v_p(r)=1 & (s=0),\\
 a-v_p(s)+c_p(d,s-1)=1 & (s>0).
 \end{cases}
\]
In particular, for $h<r$ the polynomial $P_{m,r}$ is irreducible over
$\mathbb Q$ whenever $r\mid m$ and $v_p(r)=1$, or whenever
$a=1$ and $p>\max\{r,r^2-3r+1\}$.
\end{theorem}
\begin{proof}
Frobenius on the power sums gives $P_{m,r}\equiv P_{h,r}^{p^a}\pmod p$.
This equals one precisely for $h<r$, since otherwise $[z]P_{h,r}=h$
is a unit. The only remaining test concerns the leading coefficient
of $P_{m,r}$. This is $r$ if $s=0$, and otherwise it is
\[
 \frac{m}{d+s}\binom{d+s}{s}
 =\frac{m}{s}\binom{d+s-1}{s-1}
 =\frac{m}{s!}\prod_{i=1}^{s-1}(d+i).
\]
The middle binomial has valuation $c_p(d,s-1)$ by summing
$\lfloor(d+s-1)/p^j\rfloor-\lfloor d/p^j\rfloor-\lfloor(s-1)/p^j\rfloor$
over $j\ge1$. Each term detects a carry past the lowest $j$ digits.
In the large prime case $r\nmid hp$ since $p>r>h$.
For $1\le i<s$ we have $r(d+i)\equiv ri-s\pmod p$ with
$0<ri-s\le r^2-3r+1<p$. Hence the product and $s!$ are units,
which proves the last assertion by Eisenstein and reciprocity.
\end{proof}

We next give a direct proof of real-rootedness that also controls the
relative order of the zeros and the limit of the largest one.

\begin{theorem}[Sharp uniform radius]\label{cyc:disk}
Put $b_r=(r-1)^{r-1}/r^r$. For every $m\ge r$ all zeros of
$P_{m,r}$ are simple and lie in $(-\infty,-b_r)$. Thus every rational zero
is $-1/u$ for an integer $1\le u<1/b_r$.
The largest zero increases strictly to $-b_r$ as $m\to\infty$.
\end{theorem}
\begin{proof}
First, write $F_n(x)=P_{n,r}(-x)$ locally. For $n>r$ the power sums give
$F_n=F_{n-1}-xF_{n-r}$. We claim that $F_n$ has simple positive roots
and that for $1\le k<r$, $n-k\ge1$, the roots of $F_n$ and $F_{n-k}$
strictly alternate, starting with $F_n$ whenever it has roots.
This holds through $n=r$ by $F_r=1-rx$. In the induction step let $t$
be the $j$th smallest root of $F_{n-k}$. The induction hypothesis gives
$(-1)^j F_{n-1}(t)\ge0$ (equality for $k=1$) and
$(-1)^{j-1}F_{n-r}(t)>0$. Hence $(-1)^jF_n(t)>0$.
Starting at $F_n(0)=1$ gives a root before the first such $t$ and
between each successive pair. If the degree has increased by one,
the leading sign gives the last root, including when $F_{n-k}=1$.
These account for the full degree, proving the claim.

On a path of $n$ sites the analogous polynomial $Z_n$ satisfies
$Z_n=Z_{n-1}+zZ_{n-r}$ for $n\ge1$, by conditioning on the last site.
Set $Z_n=1$ for $n\le0$. For $\rho=(r-1)/r$ and $|z|\le b_r$,
induction gives $|Z_n/Z_{n-1}|>\rho$.
Indeed $|Z_{n-1}/Z_{n-r}|>\rho^{r-1}$ by the preceding $r-1$
ratios, so the correction to one has modulus less than $1/r$.

For $m\ge2r-1$ at most one of the last $r-1$ sites can be selected.
If none is selected, the remaining path has length $m-r+1$.
Selecting one excludes its entire block of $2r-1$ sites, including
itself, from further choices. Hence
\[
 P_{m,r}=Z_{m-r+1}+(r-1)zZ_{m-2r+1},\qquad
 \left|\frac{Z_{m-r+1}}{Z_{m-2r+1}}\right|>\rho^r=(r-1)b_r .
\]
For $r\le m<2r-1$ use $P_{m,r}=1+mz$ and
$1/b_r=r(1+1/(r-1))^{r-1}\ge2r$. The rational root test and
positivity of the coefficients give the stated restriction.

Finally specialize to $z=-x$ with $x>b_r$. No $\alpha_j$ is positive,
since the maximum of $t^{r-1}(1-t)$ for $t\ge0$ is $b_r$.
Put $R=\max_j|\alpha_j|$ and $w_j=\alpha_j/R$.
The bounded real sequence $A_m=P_{m,r}(-x)/R^m=\sum_jw_j^m$ has
Ces\`aro mean zero by the geometric sum formula, since no $w_j=1$.
The mean of $|A_m|^2$ counts ordered pairs with
$w_j\overline{w_k}=1$ and is positive by a diagonal pair.
Eventual nonnegativity would imply $|A_m|^2\le rA_m$ eventually,
a contradiction. As $P_{m,r}(-b_r)>0$ by continuity from zero,
each negative value gives a zero in $(-x,-b_r)$. Strict interlacing
makes the largest zero strictly increasing, proving the limit.
\end{proof}

\section{A factor test and the spacing dichotomy}\label{sec:all}
Let $H\in\Q[z]$ be irreducible, with $H(0)\ne0$ and degree $e\ge1$.
If $z_0$ is a root, put $u=-1/z_0$, $K=\Q(u)$. The two steps in
the substitution have degrees three and two.

\begin{theorem}[Exact test for a single factor]\label{fiber:exact}
The polynomial $\mathcal T H$ is irreducible if and only if
\[
 (1-v)^3-u v^2\ \text{has no root in } K
 \quad\text{and}\quad 4u-27\notin K^2,
\]
where $K^2$ includes zero.
\end{theorem}
\begin{proof}
A root $X$ over $z_0$ satisfies $A^3-uB^2=0$. Thus $B\ne0$ since
$A=B+1$, and $u=J(X)$ belongs to $\Q(X)$. Write $v=-B$. Then
\[
 (1-v)^3=uv^2,\qquad X^2+X+v=0.
\]
Conversely each such pair gives a root of $\mathcal T H$.
If the cubic has a root in $K$, a resulting $X$ has degree at most $2e$,
so the transform of degree $6e$ is reducible. Otherwise the cubic is
irreducible and $[K(v):K]=3$. In that case $v\ne0,-2$, and
\[
 4(1-v)^3-27v^2=(1-4v)(v+2)^2,
 \qquad
 1-4v=(4u-27)\left(\frac{v}{v+2}\right)^2.
\]
A nonsquare in $K$ stays nonsquare in an extension of odd degree,
since adjoining a square root would give an intermediate field of
degree two. Thus $[\Q(X):K(v)]=2$ exactly when $4u-27$ is nonsquare
in $K$. The tower law now gives the claimed equivalence.
\end{proof}

\begin{corollary}[Real and norm tests]\label{fiber:norm}
Suppose that $u$ is a totally positive algebraic integer.
Each of the following suffices for irreducibility of $\mathcal T H$.
\begin{enumerate}
\item Every conjugate of $u$ lies in $(0,27/4)$.
\item At least one conjugate of $u$ lies in $(0,27/4)$ and
$\Nm_{K/\Q}(u)$ is not a cube in $\Z$.
\end{enumerate}
\end{corollary}
\begin{proof}
Either hypothesis makes $4u-27$ negative at some real embedding.
If $v\in K$ solves the cubic, then
\[
 v^3+(u-3)v^2+3v-1=0.
\]
This monic equation makes $v$ an algebraic integer and
$v^{-1}=v^2+(u-3)v+3$ integral as well. Therefore
$\Nm(u)=\Nm(1-v)^3/\Nm(v)^2=\Nm(1-v)^3$.
This contradicts the second hypothesis. For the first, the discriminant
of the monic cubic at any conjugate $u'$ is $u'^2(4u'-27)<0$.
Its unique real root lies in $(0,1)$ by the signs at zero and one.
All embeddings of $K$ are real, so every conjugate of $v$ lies in
$(0,1)$, contradicting $|\Nm(v)|=1$. Apply Theorem~\ref{fiber:exact}.
\end{proof}

If $H$ divides $P_{m,r}$ then $u$ is a root of the monic integral
polynomial $Y^dP_{m,r}(-1/Y)$ and all its conjugates are positive by
Theorem~\ref{cyc:disk}. For $r=2,3$ one has $b_r\ge4/27$, so all
these conjugates are strictly smaller than $27/4$. This proves universal
transfer at these spacings.

For $r\le m<2r$ we have $P_{m,r}=1+mz$ and $u=m$. A rational
root of the monic cubic must be $1$ or $-1$, forcing $m=0$ or $8$,
respectively. The integer $4m-27$ is a square exactly when
$m=k(k+1)+7$ for some integer $k\ge0$. Thus in this range
\[
 V_{m,r}\text{ is reducible}
 \quad\Longleftrightarrow\quad m=8\ \text{or}\ m=k(k+1)+7\quad(k\ge0).
\]
For each $r\ge4$ choose the first member $m$ of $7,9,13,19,27,\ldots$
of this quadratic sequence with $m\ge r$. If $m=7$ then $m<2r$.
For $k\ge1$ the difference of twice the preceding member and $m$
equals $k^2-3k+7>0$, so again $m<2r$. This proves the converse
in the first part of Theorem~\ref{all:transfer}.

\begin{lemma}[A real place from the two highest coefficients]\label{fiber:real}
Write $m=rd+s$, $0\le s<r$, and $c_j=[z^j]P_{m,r}$.
If $d\ge2$ and $d\ge r-3$, the monic reciprocal
$Y^dP_{m,r}(-1/Y)$ has at least one root in $(0,27/4)$.
\end{lemma}
\begin{proof}
Call the positive roots $u_1,\ldots,u_d$, so that
$P_{m,r}=\prod_i(1+u_i z)$. From the coefficient formula
$c_j=m(m-(r-1)j-1)!/(j!(m-rj)!)$ we obtain
\[
 \frac1d\sum_i\frac{1}{u_i}
 =\frac{c_{d-1}}{dc_d}
 =\frac{1}{s+r}\prod_{j=1}^{r-1}\left(1+\frac{d-1}{s+j}\right)
 \ge\frac{1+(d-1)/2}{2r-1}.
\]
Indeed $s+j\le2r-2$ and the product is at least one plus the sum
of the increments. For $2\le r\le4$ the bound is at least $3/14$.
For $r\ge5$ it is at least $(r-2)/(4r-2)>4/27$.
Some $1/u_i$ is therefore strictly larger than $4/27$.
\end{proof}

\begin{proof}[Proof of the prime assertion of Theorem~\ref{all:transfer}]
For $m=hp$ under the stated hypotheses the reciprocal is Eisenstein
at $p$ by Theorem~\ref{cyc:eis}. Hence $P_{m,r}$ is irreducible and
$\Nm(u)=c_d$ has $p$-adic valuation one. Also $d\ge r-3$ since
$m>r^2-3r+1$. For $d\ge2$ use Lemma~\ref{fiber:real} and
Corollary~\ref{fiber:norm}(2). For $d=1$ we have $r\le4$.
At $r\le3$ universal transfer applies. At $r=4$ one must have
$5\le m\le7$ and $p>5$, hence $m=p=7$. In this case
\[
 V_{7,4}=(X^3+X^2-2X-1)(X^3+2X^2-X-1).
\]
\end{proof}

\begin{proposition}[Lengths divisible by the spacing]\label{fiber:divisible}
Under the last hypotheses of Theorem~\ref{all:transfer}, every root $u$
of $R(Y)=Y^dP_{rd,r}(-1/Y)$ has $q$-adic valuation $e/d$, normalized
by $v_q(q)=1$. In particular $R$ is irreducible even over $\Q_q$,
and the last assertion of Theorem~\ref{all:transfer} holds.
\end{proposition}
\begin{proof}
Write $P_{rd,r}(z)=\sum_{j=0}^d c_j z^j$. We have $c_0=1$, $c_d=r$ and
\[
 c_j=\frac{rd}{j}\binom{rd-(r-1)j-1}{j-1},\qquad
 v_q(c_j)\ge e+a-v_q(j)\ge e \quad(0<j<d),
\]
because $d<q^{a+1}$. For a root $u$, the monic equation implies
$v_q(u)\ge0$. Reduction modulo the maximal ideal gives $\bar u^d=0$,
hence $v_q(u)>0$. All intermediate terms in $R(u)$ then have valuation
strictly greater than $e$. Cancellation of the two endpoint terms requires
$d v_q(u)=e$. In any monic factor over $\Q_q$, the constant term
has integral valuation, equal to the factor degree times $e/d$.
Coprimality forces this degree to be a multiple of $d$.

Now $\Nm_{\Q(u)/\Q}(u)=r$. For $s=0$ the identity in the proof of
Lemma~\ref{fiber:real} gives
\[
 \frac1d\sum_{i=1}^d\frac{1}{u_i}
 =\frac1r\binom{d+r-2}{r-1}\ge1\qquad(d\ge2).
\]
Thus some conjugate is at most one. When $r$ is not a cube,
Corollary~\ref{fiber:norm}(2) gives the desired transfer.
\end{proof}

For example, take $r=9$ and $d=3^a$ with $a\ge1$. The valuation
$2/3^a$ has denominator $d$, although $v_3(c_d)=2$ defeats the
Eisenstein test. This gives irreducibility of both polynomials in
every one of these degrees.

\section{Signed traces and two cycle polynomials}\label{rec:sec}
At spacing three the characteristic polynomial for the counting
sequence is cubic. Taking reciprocals of its roots connects the
rational zeros of the counting polynomial to traces of negative
powers. We give the positive and negative trace lists together,
since the same calculation certifies both.

For $n\in\mathbb Q^\times$ let $t_1,t_2,t_3$ be the roots, with multiplicity, of
$T^3+nT+n$, and write $S_j(n)=\sum_i t_i^j$ for $j\in\mathbb Z$.
\begin{theorem}\label{rec:trace}
For $m\ge2$ the complete list of pairs $(m,n)$ with $S_m(n)=0$ is
\[
 (6,3/2),\quad (8,4),\quad (9,1/3),\quad (10,15/2),\quad (11,1),\quad (13,2).
\]
For $m\ge1$ the complete list with $S_{-m}(n)=0$ is
\[
 (3,-3),\quad (4,-4),\quad (5,-5),\quad (8,-2),\quad (8,-6).
\]
Equivalently the same two lists apply to the power sums of the roots of
$T^3+cT+d$ for $c,d\in\mathbb Q^\times$ upon setting $n=c^3/d^2$.
\end{theorem}
\begin{proof}
Multiplying the roots of the last cubic by $c/d$ gives the normalized
cubic, so vanishing is preserved for either sign of the exponent.

\smallskip\noindent
\emph{Positive powers.}
Logarithmic expansion of $1+nz^2+nz^3$ gives
\[
 S_m(n)=\sum_{\lceil m/3\rceil\le j\le\lfloor m/2\rfloor}
 \frac{m}{j}\binom{j}{m-2j}(-n)^j .
\]
The coefficients are integers by Newton's identities, or by writing
$m=2j+(m-2j)$ and using the binomial absorption identity. Thus negative
$n$ gives a positive sum. Suppose $n=a/b>0$ is in lowest terms.
Remove the lowest power and write $m=3k+i$ with $0\le i\le2$.

If $i=0$ the constant after removal is $3$, so $a\mid3$.
If $i=1$, divide further by $mk/2$. The normalized coefficient
of $(-n)^j$ is
\[
 \frac{2\prod_{s=1}^{2j}(k-s)\prod_{s=1}^j(k+s)}{(3j+2)!}.
\]
The coefficient at $j=0$ is one. For any prime $q\ge7$ dividing $a$,
$v_q((3j+2)!)\le(3j+1)/6<j$ for $j\ge1$. If $q=3,5$ and
$q^2\mid a$, use $(3j+1)/2<2j$ for $j\ge2$, and $v_q(5!)=1$
for $j=1$. If $4\mid a$, the two products contain $(2j)!j!$ as
a divisor. The numerator including $a^j$ has valuation at least
$1+2j+j+\lfloor j/2\rfloor$, hence at least $3j+2$ for $j\ge2$
and at least four at $j=1$. Both bounds exceed the
denominator valuation. Each forbidden prime would make the normalized
sum one modulo $q$, whence $a\mid30$.
If $i=2$, divide by $m$. The coefficient of $(-n)^j$ is
$\binom{k+j}{3j}/(3j+1)$. For odd $q$ one has
$v_q(3j+1)<j$ for $j\ge1$, by coprimality at three and
$5^j>3j+1$ otherwise. Likewise $v_2(3j+1)<3j$. Hence $a\mid4$.

For even $m$ the leading coefficient in absolute value is two, so $b\mid2$.
For odd $m=2h+1$ it is $m$. Divide by $m(-n)^h$ and write the
coefficient of $(-1/n)^j$ as $\binom{h-j-1}{2j}/(2j+1)$.
For $j\ge1$ the bounds $5^j>2j+1$ and $3^{2j}>2j+1$, together with
oddness of the denominator, imply $b\mid3$. If $b=3$ then $3\mid m$
and $a=1$. For $b=1$ the possible numerators are
$1,2,3,4,5,6,10,15,30$. For $b=2$ only the odd ones in this
list remain. These restrictions leave the fourteen rows below.

\smallskip\noindent
\emph{Negative powers.}
The numbers $y_i=-1/t_i$ satisfy $y_i^3-y_i^2-1/n=0$.
Put $z=1/n$. Their $m$-th power sum is
\[
 P_m(z)=\sum_{j=0}^{\lfloor m/3\rfloor}
 \frac{m}{m-2j}\binom{m-2j}{j}z^j
\]
by the expansion of $-\log(1-u-zu^3)$. It has integral coefficients by
Newton's identities, constant one and positive coefficients. The rational
root test forces $n=-r$ with $r$ a positive integer. For $r\ge7$,
$y^3-y^2+1/r$ takes alternating signs near $-\infty$, at $0$, $2/3$
and $1$. Its three roots satisfy $x<0<y<w<1$. Since $x+y=1-w>0$,
even the odd power sums are positive. Thus only $1\le r\le6$ remain.

\smallskip\noindent
\emph{Lifting in both directions.}
In the first table take $\xi=bt$ for $t^3+nt+n=0$ and
$\xi^3=-ab\xi-ab^2$. In the second take $\xi=-r/t$ for
$n=-r$, so $\xi^3=r\xi^2-r^2$. Write $Z_j$ for the trace of
multiplication by $\xi^j$ in the corresponding cubic algebra.
The second table starts at $j=-1$ since $Z_{-1}=0$.
In both tables $\xi^d\equiv c\pmod q$ in the integral cubic algebra,
$q\nmid c$, and $I$ contains exactly the indices with $Z_i\equiv0\pmod q$
in $[0,d-1]$ or $[-1,d-2]$, respectively. At each such $i$,
$Z_i=0$ exactly and the last column gives $Z_{i+d}/q\bmod q$.
\[
\begin{array}{r|rrr|l|l}
 n&q&d&c&I&Z_{i+d}/q\\\hline
1&47&46&1&1,11&25,21\\
2&71&70&1&1,13&8,66\\
3&11&10&1&1&3\\
4&79&78&1&1,8&9,46\\
5&61&60&1&1&28\\
6&23&11&22&1&22\\
10&19&18&1&1&18\\
15&283&47&45&1&194\\
30&97&32&1&1&39\\
1/2&19&18&1&1&17\\
3/2&71&35&70&1,6&40,56\\
5/2&31&30&1&1&3\\
15/2&29&28&1&1,10&2,18\\
1/3&131&65&130&1,9&75,21
\end{array}
\qquad
\begin{array}{r|rrr|l|l}
 r&q&d&c&I&Z_{i+d}/q\\\hline
1&59&58&1&-1&41\\
2&13&21&1&-1,8&8,12\\
3&47&46&1&-1,3&23,27\\
4&47&23&46&-1,4&26,33\\
5&53&52&1&-1,5&50,9\\
6&31&30&1&-1,8&24,30
\end{array}
\]
To check each entry with $\xi^3=A\xi^2+B\xi+C$ start at $(1,0,0)$,
iterate $(u,v,w)\mapsto(Cw,u+Bw,v+Aw)$ and take the trace
$3u+Av+(A^2+2B)w$. The two rows of initial traces are
$(3,0,-2ab)$ and $(3,r,r^2)$, respectively, and the cubic gives
the whole recurrence. The file \texttt{verify.py} checks all 548 and 230 positions, respectively, by both calculations.

Write $\xi^d=c+qW$. In the localization at $q$, the element $\xi$
is invertible since $\xi^d$ reduces to a nonzero scalar. Thus the
signed initial index is permitted. If $i\notin I$, then
$Z_{i+dh}\equiv c^h Z_i\not\equiv0\pmod q$ for $h\ge0$. For $i\in I$
and $h\ge1$ the binomial expansion gives
\[
 \frac{Z_{i+dh}}{qh c^{h-1}}
 \equiv \operatorname{Tr}(\xi^i W)=Z_{i+d}/q\not\equiv0\pmod q.
\]
Indeed the terms of order $j\ge2$ have scalar coefficient
$q^{j-1}c^{1-j}\binom{h-1}{j-1}/j$, with valuation at least
$j-1-v_q(j)\ge1$ since $q$ is odd. This completes the two lists.
\end{proof}

Write $P_m(z)=P_{m,3}(z)$. The numbers $-1/t_i$ solve $y^3-y^2-1/n=0$, so $S_{-m}(n)=(-1)^mP_m(1/n)$. For positive exponents the generating identity $-\log(1+nu^2+nu^3)=\sum_{m\ge1}S_m(n)u^m/m$ gives
\[
 S_m(n)=\sum_{m/3\le k\le m/2}\frac{m}{k}\binom{k}{m-2k}(-n)^k.
\]
\begin{corollary}\label{rec:graphs}
For the labelled cycle $C_m$ with $m\ge3$, write $D_m(z)$ for its
independent domination polynomial and $I_m(z)$ for the independence
polynomial of its square. Their nonzero rational roots, recorded as
$(m,z)$, are precisely the first list of Theorem~\ref{rec:trace} with
$z=-n$ and the second with $z=1/n$, respectively.
\end{corollary}
\begin{proof}
Fix a cyclic orientation. A maximal independent set of size $k$ has
successive gaps two or three. Mark one selected vertex, choose the
$m-2k$ gaps of length three and forget the mark. The count is
$\frac{m}{k}\binom{k}{m-2k}$. A nonempty independent set in the square
instead has all gaps at least three. Ordered compositions with this
constraint give
\[
 \frac{m}{k}\binom{m-2k-1}{k-1}
 =\frac{m}{m-2k}\binom{m-2k}{k}
 \qquad (1\le k\le\lfloor m/3\rfloor).
\]
Including the empty set for the square gives
$D_m(z)=S_m(-z)$ and $I_m(z)=P_m(z)$, as required.
For a cycle recurrence see M.~Dod,
\emph{The independent domination polynomial}, \cite[Theorem 4.4, for $m\ge7$]{Dod},
and J.~I.~Brown and R.~Hoshino, \emph{Independence polynomials of
circulants with an application to music}, \cite[Theorem 3.3]{BH}.
\end{proof}

\section{The reciprocal pullback}
Set $A=X^2+X+1$, $B=X(X+1)$ and $J=A^3/B^2$. For integral $j$ put
$F_j=X^j+1+(-1-X)^j$. The three bases are roots of
$T^3-AT+B$. Normalization sends the parameter to $-J$, giving
\[
 F_m=(-B/A)^m D_m(J),\qquad
 G_m:=(-B)^m F_{-m}=(-A)^m I_m(-1/J).
\]
Indeed, scaling the three bases by $-A/B$ gives roots of
$T^3-JT-J$. Hence $F_j=(-B/A)^j S_j(-J)$ for every integer $j$,
which gives both identities by the preceding graph formulas.
Write $m=3h+s$, $0\le s\le2$, and $U_m=G_m/A^s$. The formula for
$I_m$ shows that $A$ occurs in $G_m$ with precisely this multiplicity.

\begin{theorem}\label{rec:sextics}
For every $m\ge3$ the polynomial $U_m$ is squarefree of degree $6h$.
Its irreducible factors over $\mathbb Q$ correspond bijectively to
those of $I_m$, with degrees multiplied by six. All roots of $I_m$
are real and strictly less than $-4/27$. The complete list of sextic
factors of $U_m$, up to scalar, is given by
\[
 Q_{-r}=A^3-rB^2,\qquad (m,r)=(3,3),(4,4),(5,5),(8,2),(8,6).
\]
In particular $U_8=Q_{-2}Q_{-6}$, and for $3\le m\le11$ all other
$U_m$ are irreducible.
\end{theorem}
\begin{proof}
In the variable $x=-X$ one has
\[
 (-1)^m G_m(-x)=x^m+(1-x)^m+(-1)^m[x(1-x)]^m .
\]
Hence $U_m(-x)$ has degree $6h$ with leading and constant coefficients
equal to units in $\mathbb Z$. Its roots are algebraic units. Its root
set is stable under $x\mapsto1-x$ and $x\mapsto1/x$, which preserve
$J(-x)$ and generate the group of six permutations of $0,1,\infty$.

Put $x=e^{i\theta}/(2\cos\theta)$, $0<\theta<\pi/3$. Then
$1-x=\overline x$, and the zero equation becomes
\[
 2\cos(m\theta)(2\cos\theta)^m+(-1)^m=0.
\]
At $\theta=j\pi/m$, $0\le j\le h$, the first summand alternates
in sign and has magnitude at least two. This produces $h$ distinct
upper half-plane roots, with $2h$ roots after conjugation, on the
vertical segment $|x|=|1-x|<1$. They avoid the removed factor $A(-x)$.
Inversion maps them to $|x|>1$, $|1-x|=1$, and reflection $x\mapsto1-x$
then gives $|1-x|>1$, $|x|=1$. The three disjoint sets exhaust degree
$6h$, proving simplicity. Each group orbit has six elements, two on
each arc. On the vertical segment $u=|x|^2\in(1/4,1)$ and
$J(-x)=(1-u)^3/u^2\in(0,27/4)$. Thus each of the $h$ group orbits
gives a root $-1/J(-x)<-4/27$ of $I_m$. Distinct orbits give distinct
values since every fiber of $J$ has at most six points.

From the displayed formula for $G_m$ we have
$U_m=(-1)^m A^{3h}I_m(-1/J)=(-1)^m V_{m,3}$.
By Theorem~\ref{all:transfer}, the transform of each irreducible
factor of $I_m$ is irreducible. Distinct factors have disjoint preimages,
since neither $A$ nor $B$ can vanish at a root of $U_m$.
Corollary~\ref{rec:graphs} gives the sextic factors. For $m\le11$,
$h\le3$, so a reducible $I_m$ must have a rational root. The only
such case with $h>1$ is $m=8$, where $I_8=(1+2z)(1+6z)$.
\end{proof}

\section{Irreducibility at prime multiples}\label{sec:mult}
\begin{corollary}\label{rec:eisenstein}
The polynomials $I_m$ and $U_m$ are irreducible for $m\ge3$ in any of
the families
\[
 m=p,\qquad m=2p,\qquad m=3^a,\qquad m=2\cdot3^a,
 \qquad p\text{ prime},\quad a\ge1.
\]
\end{corollary}
\begin{proof}
The case $m=4$ is linear on the invariant side. Otherwise take $p$
as indicated in the first two families and $p=3$ in the last two.
The power-sum expression for $P_m$ gives
$P_{kp}(z)\equiv P_k(z)^p\pmod p$. Since $P_1=P_2=1$,
we have $I_m(z)\equiv1\pmod p$. Its leading coefficient for
$s=0,1,2$ is respectively $3,m,m(h+1)/2$. The relevant coefficient
has $p$-adic valuation one, since $3(h+1)=m+1$ in the last case.
Thus $Y^h I_m(-1/Y)$ is Eisenstein at $p$. Apply
Theorem~\ref{rec:sextics}.
\end{proof}

\begin{theorem}\label{rec:tripleprime}
For every prime $p$, both $I_{3p}$ and $U_{3p}$ are irreducible
over $\mathbb Q$.
\end{theorem}
\begin{proof}
The primes two and three are covered above. Let $p\ge5$ and set
$R(Y)=Y^p I_{3p}(-1/Y)$. Then $R(Y)\equiv(Y-3)^p\pmod p$.
By Corollary~\ref{rec:graphs} it has no rational root. Any nontrivial
factorization would thus give two monic integral factors each of degree
at least two. Their reductions are powers of $Y-3$, so both factors
and both derivatives vanish at three modulo $p$. Consequently
$p^2\mid R'(3)$.

To rule this out let $y_i$ be the roots of $y^3-y^2+1/Y=0$ and set
$w_i=Yy_i^3$. Then $R(Y)=\sum_i w_i^p$ and the $w_i$ satisfy
\[
 f_Y(w)=w^3-(Y-3)w^2+3w+1=0.
\]
Indeed their sum is $Y-3$, their product is $-1$, and the three
pair products $y_i y_j$ with $i<j$ have sum zero and product $Y^{-2}$,
so their cubes have sum $3Y^{-2}$. At $Y=3$ the discriminant is
$-135$. For $p=5$ the coefficient formula gives $R(Y)=Y^5-15Y^4+75Y^3-140Y^2+75Y-3$
and $R'(3)/5\equiv4\pmod5$. For $p\ge7$ put $f=f_3$. Implicit
differentiation gives $dw_i/dY=w_i^2/f_Y'(w_i)$, where the prime
denotes the derivative in $w$. All denominators at three are units
above $p$. With $a,b,c$ the three distinct roots of $f$ in a splitting
field modulo $p$ and $\sigma$ the Frobenius permutation, reduction gives
\[
 R'(3)/p\equiv L_\sigma:=
 \sum_{u\in\{a,b,c\}}\frac{u\,\sigma(u)}{f'(u)}.
\]
Lagrange interpolation gives $\sum 1/f'(u)=0$ and $\sum u^2/f'(u)=1$.
Thus $L_{\rm id}=1$. For a transposition fixing $c$ one gets
$(c^2-ab)/f'(c)=-3/f'(c)$. For the two cycles of order three
write $L_+,L_-$ with the positive cycle taking $a$ to $b$ to $c$.
Then $L_++L_-=-1$ since $a+b+c=0$. For the difference, multiplying the term indexed by $a$
by $\Delta=(a-b)(b-c)(c-a)$ gives $-a(b-c)^2$. Summing the three
terms and using $\sum_{\rm sym}a^2 b=-3abc$ gives
\[
 \Delta(L_+-L_-)=-\sum_{\rm cyc}a(b-c)^2=9abc=-9,
 \qquad \Delta^2=-135.
\]
This gives $L_+L_-=(1+81/135)/4=2/5$.
In each case $L_\sigma\ne0$, contradicting the necessary divisibility.
Theorem~\ref{rec:sextics} transfers irreducibility to $U_{3p}$.
\end{proof}

Together Theorems~\ref{rec:trace}, \ref{rec:sextics}, \ref{rec:tripleprime} and Corollary~\ref{rec:eisenstein} prove Theorem~\ref{c}. For example at $p=17$ the value $R(3)$ vanishes modulo $17^2$, while $R'(3)/17\equiv12\pmod{17}$. Thus evaluation alone would miss this case.
\paragraph{An example of the carry criterion.}
At spacing four and $m=3p$ with $p>5$, the prime bound in Theorem~\ref{cyc:eis} applies directly. For $m=12$ and $p=3$ we instead have $h=4$ and the reciprocal Eisenstein test fails. At $m=8$ the polynomial is $1+8z+4z^2$ with discriminant $48$. It is irreducible over $\Q$ although the reciprocal test fails at every prime, since $v_2(4)=2$.
\section{Scope and open problems}
Two questions remain distinct. The carry criterion decides exactly
when the reciprocal polynomial is Eisenstein at a given prime.
The example \(P_{8,4}\) shows that an irreducible polynomial can
escape this test at every prime. Theorem~\ref{fiber:exact} decides
whether an individual irreducible factor stays irreducible under
\(\mathcal T\). At spacings \(r\ge4\) we have classified the
obstructions in the linear range. A classification of the
exceptional pairs in degrees \(d\ge2\) remains open.

The relation to reciprocal power sums uses spacing three. The
positive powers in the Mirimanoff problem require a separate
irreducibility argument.
\section{Code and reproducibility}
For the code, data and reference outputs for all three papers, see \cite{NormCode} (Zenodo DOI \href{https://doi.org/10.5281/zenodo.25884860}{10.5281/zenodo.25884860}). Build and test instructions are in the README file in the Verification directory.

The file \texttt{verify.py} checks the signed trace tables and compares the graph coefficients with direct subset enumeration for $3\le m\le18$. The file \texttt{crosscheck.py} checks the derivative for primes from five to 499. The file \texttt{spacing.py} verifies the carry test and the path formula for $2\le r\le30$ and $r\le m\le400$. The file \texttt{transfer.py} uses exact rational factorization to test
the transform at spacings two and three through $m=26$, one counterexample
at each spacing four through 100, and the prime families for
$r\le9$, $p<67$ and $d\le9$. It also checks the divisible lengths
specified in the script. These tests illustrate the proofs and impose
no cutoff on the theorems.

\subsection*{Use of AI and verification}
ChatGPT and Codex assisted with mathematical exploration, proof drafting, code and checks. The lifting tables can be checked by the recurrence of
Theorem~\ref{rec:trace}. The proof has not been formally verified.

\end{document}